\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Capacity Spectra with a Prescribed Stabilizer}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Capacity Spectra of Transitive Actions with a Prescribed Point Stabilizer},
  pdfkeywords={Finite permutation groups, point stabilizers, normal cosets, Fitting height, wreath products}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newcommand{\F}{\mathbb F}
\newcommand{\Zc}{\mathcal Z}
\newcommand{\J}{\mathcal J}
\newcommand{\U}{\mathcal U}
\newcommand{\W}{\mathcal W}
\newcommand{\chh}{g_{\rm ch}}
\newcommand{\Spec}{\operatorname{Spec}_{\rho}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}{\trianglelefteq}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Capacity Spectra of Transitive Actions\\with a Prescribed Point Stabilizer}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Fix a finite group $B$. In a faithful transitive action of degree
greater than one with stabilizer $B$, let $\rho$ be the least number
of chain centralizers with intransitive intersection, or $\infty$
if no such intersection exists. As the acting group varies, the
finite values of $\rho$ form an initial interval. Every decrease
can be realized by a split extension with prime-power kernel while
keeping the same stabilizer. For $B\ne1$ we bound the endpoint
using simultaneous congruences modulo normal subgroups of $B$.
The bound is exact under a condition on sections that holds for
all solvable groups of Fitting height at most three. For nilpotent
$B\ne1$ the endpoint is one plus the maximum multiplicity of a
simple module in a homogeneous elementary abelian normal section.
For arbitrary $B$ we reduce realization of each proposed quotient
image to a core-freeness test in a sequence of virtually nilpotent
groups. Each stage is decidable.
\end{abstract}



\section{What does a point stabilizer determine?}\label{sec:intro}

Consider the regular action of a finite group. Every proper normal
subgroup is intransitive. If we permit a nontrivial point stabilizer,
several transitive normal subgroups may have intransitive intersection,
even when every proper subfamily still has transitive intersection.
We study the smallest such failure among a canonical family of normal
subgroups. How large can this number be if we specify only the
isomorphism type of the stabilizer? Which intermediate values occur?

\subsection{Capacity and projection tests}
All groups are finite unless explicitly stated otherwise. We consider actions of degree greater than one. We write
$G/B$ for the set of left cosets of $B<G$. The action of $G$ is faithful
exactly when $\core_G(B)=\bigcap_{g\in G}gBg^{-1}=1$. A normal
subgroup $N$ acts transitively exactly when $BN=G$.

Let $\J(G)$ consist of the nonidentity normal subgroups $J$ of $G$
with a unique maximal proper $G$-normal subgroup $J^-$ inside $J$.
These are the join-irreducible elements of the normal subgroup lattice.
For a maximal chain $c$ in the inclusion order on $\J(G)$ put
\[
 Z_G(c)=\bigcap_{J\in c} C_G(J/J^-),\qquad
 \Zc(G)=\{Z_G(c):c\text{ a maximal chain in }\J(G)\}.
\]
Here $C_G(J/J^-)=\{g\in G:[J,g]\le J^-\}$. A chain need not be
a chief series. For any proper subgroup $B<G$, define
\begin{equation}\label{eq:capacity}
 \rho(G,B)=\min\bigl\{|\mathcal A|:\mathcal A\subseteq\Zc(G),\
                 B\bigcap_{Z\in\mathcal A}Z\ne G\bigr\},
 \qquad \min\varnothing=\infty.
\end{equation}
The empty intersection is $G$. We write $\Spec(B)$ for the set of
these values over all core-free embeddings of $B$ as a proper
subgroup, with no restriction on the permutation degree.

To recall the motivation, for a subgroup $I$ of a product with $s$
coordinates write
\[
 I^{[k]}=\{x:\operatorname{pr}_A(x)\in\operatorname{pr}_A(I)
                    \text{ for all }A\subseteq\{1,\ldots,s\},\ |A|\le k\}.
\]
For a \emph{fixed} faithful transitive action, the integers $k\ge2$
for which the action is the faithful image of $I^{[k]}$ acting on
$I^{[k]}/I$, for some product and $I$, are exactly $k<\rho(G,B)$
\cite[Theorem A]{Li}. The values $1$ and $2$ thus have the same
empty range of test arities, but describe different intersection
behaviour. Here even the acting group varies. We use the definition
\eqref{eq:capacity} directly and prove the group-theoretic facts needed below.

For example, in $G=S_3^3$ choose a transposition in each factor and
identify the subgroup they generate with $\F_2^3$. The kernels of
$t_1$, $t_1+t_2$ and $t_1+t_2+t_3$ in this subgroup all have type
$C_2^2$. The three coset actions of $G$ all have degree $54$, yet
their capacities are $1,2,3$, respectively. Example~\ref{ex:parity}
derives the general form of this calculation.

\subsection{Two invariants of the stabilizer}
Let $\U=(U_i)_{i=1}^s$ be a nonempty family of distinct normal
subgroups of $B$. Define
\[
 \delta_{\U}: B\longrightarrow\prod_i B/U_i,\qquad
 b\longmapsto (bU_i)_i,\qquad I_{\U}=\delta_{\U}(B).
\]
The \emph{projection order} $g(\U)$ is the least $k\ge1$ with
$I_\U^{[k]}=I_\U$. Equivalently, for an arbitrary choice of cosets
$b_iU_i$ one tests whether they have a common point by checking
all subfamilies of size at most $g(\U)$, and this order is minimal. The family of kernels stays fixed in this definition.
We then maximize over families subject to the constraint that all chain centralizers occur.
\begin{equation}\label{eq:g}
   \chh(B)=\max_{\U\supseteq\Zc(B)} g(\U).
\end{equation}
The requirement to include certain coordinates matters. A coordinate
with small kernel can detect failures that would take many other
coordinates to detect.

For $P\norm B$ let $\mu_B(P)$ be the greatest $d\ge1$ such that
there are $B$-normal subgroups $K\le W\le P$ with
\[
 W/K\simeq V^d
 \quad\text{as $B$-modules for a simple $\F_pB$-module $V$ and some prime $p$.}
\]
The action is by conjugation and the section is elementary abelian.
Use zero if no such section exists. Write $\mu(B)=\mu_B(B)$ and
$\mu_F(B)=\mu_B(F(B))$, where $F(B)$ is the Fitting subgroup.

\begin{mainA}[Interval and bounds]
For $B\ne1$ the maximum finite capacity $R(B)$ exists and
\[
 \Spec(B)=\{1,\ldots,R(B)\}\cup\{\infty\},\qquad
 \max\{2,1+\mu_F(B)\}\le R(B)\le
 \max\{2,\chh(B)\}\le\max\{2,1+\mu(B)\}.
\]
If $\rho(G,B)=r<\infty$ in a faithful action, then for each
$1\le s<r$ and each prime $\ell\nmid |G|$ there is an
$\ell$-group $P$ such that $P\rtimes G$ acts faithfully on its
cosets of the same $B$ with capacity $s$. For $B=1$ the spectrum
is $\{1,\infty\}$.
\end{mainA}

\begin{mainB}[Exact endpoint]
Let $B\ne1$. Suppose no pair consisting of a section $C$ of $B$ and
a prime $p$ satisfies all three of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $C$ has a unique minimal normal subgroup, central of order $p$.
\item $C$ has no nontrivial $p$-group quotient.
\item $p$ divides $|C/O_p(C)|$.
\end{enumerate}
Then $R(B)=\max\{2,\chh(B)\}$. This includes every solvable $B$
of Fitting height at most three.
\end{mainB}

A section is a quotient of a subgroup, and $O_p(C)$ is the largest
normal $p$-subgroup of $C$. The exclusion in Theorem B is sufficient.
The argument does not assert failure of the formula if such a
section occurs.

\subsection{The general realization problem}
Fix $\U\supseteq\Zc(B)$, write $I=I_\U$ and consider a subgroup
$I<T\le I^{[2]}$. Its \emph{first differing projection size} is
\[
 r(T)=\min\{|A|:\operatorname{pr}_A(T)\ne\operatorname{pr}_A(I)\}.
\]
Here $r(T)$ is always taken relative to the specified $I$. For $n\ge1$, say that $(\U,T)$ passes stage $n$ if there is a finite
group $E$ containing $B$ core-freely and mapping onto $T$ by a map
extending $\delta_\U$, such that every left-normed commutator on
$n$ copies of each coordinate kernel $\ker(E\to B/U_i)$ is trivial,
in every order.

\begin{mainC}[Realization at a fixed stage]
Given $B\ne1$, $\U$, $T$ as above and $n\ge1$, one can decide
whether $(\U,T)$ passes stage $n$, with no bound prescribed on
$|E|$. The pair passes if and only if the natural map from $B$ to
the virtually nilpotent group $\Gamma/D_n$ constructed in
Section~\ref{sec:universal-marked} is a core-free embedding. The numbers
\[
 R_n(B)=\max\bigl(\{2\}\cup\{r(T):(\U,T)\text{ passes stage }n\}\bigr)
\]
are nondecreasing and eventually equal $R(B)$.
\end{mainC}

Merely approximating $R(B)$ from below is possible by enumerating
finite actions in order of group size. The extra assertion is that
for a specified target and repetition count one can also certify
a negative answer. The proof gives no general bound on the stage of
the last increase.

\subsection{Method and relation to previous work}
We first replace the chain condition by a repeated commutator test
and construct an extension realizing a prescribed list of normal
subgroups. Merging several members of a smallest failing family then
lowers the capacity. For the opposite direction we intersect the
ambient kernels with $B$. This turns the first failure of transitivity
into a first failure of simultaneous congruences.

For normal subgroups, $g(\U)\le2$ precisely when the corresponding
congruences form a Chinese remainder tuple in the sense of
Campercholi, Casta\~no and Zigar\'an \cite{CCZ}. Indeed, two
cosets intersect if and only if their representatives agree modulo
the product of their kernels, which represents the join of the two
congruences. Our question also involves higher projection orders
and the realization of the resulting data by a faithful action.

The Helly dimension of a finite group concerns arbitrary subgroup
cosets. In the abelian case Domokos and Szab\'o
\cite[Corollary 2.3]{DS} obtain the minimal number of generators
plus one. We need cosets of subgroups invariant under an ambient
group and, separately, the constraint in \eqref{eq:g}. The former
leads to the homogeneous sections in Theorem A. The latter creates
a lifting problem because the diagonal map may kill part of the
prescribed stabilizer. We solve it under the hypotheses of Theorem B
using split extensions at individual primes and a wreath product.
The proof of Theorem C uses a free product in place of those lifts.
Examples in Section~\ref{sec:examples} show that even the number of
generators and the unrestricted normal-coset bound can be poor
predictors of the endpoint.

\section{Chains and repeated commutators}\label{sec:chains}

For normal subgroups use left-normed brackets, with
$[x,y]=x^{-1}y^{-1}xy$ and $[N]=N$. Removing an entry from a
bracket of length at least two can only enlarge the result, since
$[X,Y]\le X\cap Y$ and brackets are monotone. Brackets distribute
over products of normal subgroups in each variable. Write $R_N(V)$
for the stable value of $V,[V,N],[V,N,N],\ldots$. This operator is
monotone, idempotent and commutes with passage to a quotient.

We use a form of the chain criterion of \cite[Theorem 3.2]{Li}. For background
on the finite description of commutator sequences in a broader
algebraic setting see \cite{AM}.

\begin{definition}
A list $N_1,\ldots,N_s$ of normal subgroups of $G$ is
\emph{nonpersistent} if for every $Z\in\Zc(G)$ at least one $N_i$
is contained in $Z$. We allow repetitions. For the trivial group
take the empty chain with centralizer $1$.
\end{definition}

\begin{lemma}\label{lem:words}
For a nonempty list the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The list is nonpersistent.
\item For some $m\ge1$ every left-normed bracket on the list containing at
least $m$ copies of each indexed entry is trivial.
\item Starting at $G$ and applying $R_{N_i}$ once for each index
gives $1$ in every order.
\end{enumerate}
\end{lemma}
\begin{proof}
Every normal subgroup is a product of join-irreducibles below it,
by induction on its order. A nontrivial bracket on entries
$L_1,\ldots,L_t$ therefore gives a path
\[
 J_1\le L_1,\qquad J_{a+1}\le[J_a,L_{a+1}]
       \quad(1\le a<t),\qquad J_a\in\J(G).
\]
Indeed, distribute over the factors of $L_1$ and keep one giving
a nontrivial remaining bracket. Repeat for each successive partial
bracket. This path descends weakly. For $m>|\J(G)|+1$ an
occurrence of each index must leave its current $J$ unchanged.
Then $[J,N_i]=J$, so $N_i$ fails to centralize $J/J^-$.
Extending the path to a maximal chain contradicts (a). This proves
(b), and (b) implies (c) by taking sufficiently long blocks
and deleting the initial $G$, which can only enlarge the bracket.

If (a) fails, choose for each index an element $J$ of the same
chain on which $[J,N_i]\not\le J^-$. This says $[J,N_i]=J$.
Order the indices by decreasing chosen $J$. Each stable operation
preserves a subgroup containing its chosen $J$, since its input
contains that $J$. The final output is nontrivial.
\end{proof}

In particular, nonpersistence passes to images, to smaller entries
in a subgroup, and to lists with additional entries. It can be
checked by a jointly injective family of homomorphisms by taking the
largest of the finitely many repetition counts in the images.
We shall also use this observation for subgroups of direct products.
For a single normal subgroup the criterion is just nilpotence.
Thus
\begin{equation}\label{eq:F}
 \bigcap_{Z\in\Zc(G)} Z=F(G).
\end{equation}
Indeed every nilpotent normal subgroup is contained in this
intersection, and the intersection itself passes the singleton
test. In particular $\rho(G,B)=\infty$ exactly when $BF(G)=G$.
The list of all $Z\in\Zc(G)$ is nonpersistent by definition.
Intersecting this list with any subgroup $B$ gives a nonpersistent
list in $B$. This last implication does not require a correspondence
between the chains of the two groups.

\section{Realization and the absence of gaps}\label{sec:realization}

For $H<E$ and a list $\W=(W_i)$ of normal subgroups write
$d_E(H;\W)$ for the smallest number of entries with intersection
$L$ such that $HL\ne E$, with the usual value $\infty$. We first
turn this number into a capacity. The construction controls the
core even when the original embedding has nontrivial core.

\begin{lemma}[Realization]\label{lem:real}
Suppose $\W$ is nonempty and nonpersistent in $E$. For every prime
$\ell\nmid |E|$ there is an $\ell$-group $P$ with an action of $E$
such that, in $G=P\rtimes E$,
\[
 \core_G(H)=\core_E(H)\cap\bigcap_i W_i,\qquad
 \rho(G,H)=d_E(H;\W).
\]
\end{lemma}
\begin{proof}
Write $V_i=\F_\ell[E/W_i]$ for the regular module inflated to $E$.
Fix $i$, omit the subscript and write $V^*=S_1\oplus\cdots\oplus S_d$
as a sum of simple modules, using Maschke's theorem. Let $P_i$
be the block upper unitriangular group on
$\F_\ell\oplus V\oplus\cdots\oplus V$ with $d$ copies of $V$.
The action of $e\in E$ is conjugation by
$\diag(1,R(e),\ldots,R(e))$, where $R$ is its action on $V$.
The action on the first row already has kernel $W_i$.
Set $P=\prod_i P_i$ and write $\widetilde W_i=P\rtimes W_i$.

In the first block row of $P_i$ take the subgroups
\[
 J_a=0^{a-1}\oplus S_a\oplus(V^*)^{d-a},\qquad 1\le a\le d.
\]
These are normal in $G$ because conjugation by $P_i$ only adds
later entries. Any $G$-normal subgroup of $J_a$ projecting
nontrivially to column $a$ contains the full tail. Indeed, bracketing
a row having nonzero entry $u$ there with a transvection in block
$(a,b)$ gives an arbitrary entry $uM$ in column $b>a$ as $M$
varies over $\End(V)$. Since the field is prime, the image of
the row subgroup in $S_a$ is a linear subspace. It is invariant
under $E$, so it equals $S_a$ by simplicity. Together with the
tail this gives all of $J_a$. Thus
$J_a$ is join-irreducible with predecessor the full tail. The $J_a$
form a chain, and the common centralizer of their chief factors is
$\widetilde W_i$ by faithfulness of the regular quotient action.
Extending the chain gives some $Z\in\Zc(G)$ inside $\widetilde W_i$.

Conversely each $Z\in\Zc(G)$ contains some $\widetilde W_i$.
Indeed, project $G$ to $E$ and to all $P_i\rtimes(E/W_i)$.
These maps are jointly injective. The projected list is
nonpersistent in $E$ by hypothesis and in the $i$th semidirect
product because its $i$th entry is the nilpotent group $P_i$.
Apply Lemma~\ref{lem:words}. The two containment statements let us
replace each member of a failing intersection by a smaller member
of the other family. The two minima therefore agree, and the
minimum for the $\widetilde W_i$ is $d_E(H;\W)$ by projection.

Finally a normal subgroup of $G$ contained in $H$ centralizes
$P$, since its commutator with $P$ lies in $H\cap P=1$.
Conversely the part of $\core_E(H)$ acting trivially on $P$ is
normal in $G$. This gives the core formula.
\end{proof}

\begin{proposition}\label{prop:lowering}
Every finite capacity $r$ can be lowered to any prescribed
$1\le s<r$ as in Theorem A. Every nontrivial $B$ admits capacities
$1,2,\infty$.
\end{proposition}
\begin{proof}
Choose $Z_1,\ldots,Z_r$ witnessing \eqref{eq:capacity} and put
$b=r-s+1$. Append $Z_1\cap\cdots\cap Z_b$ to the full list
$\Zc(G)$. The new list remains nonpersistent. Its minimum is at
most $s$, by taking the appended entry and the last $r-b$ old
entries. Fewer than $s$ entries expand to fewer than $r$ old ones,
so the minimum is exactly $s$. Apply Lemma~\ref{lem:real} with
$E=G$ and $H=B$.

For $B\ne1$ take $E=B\times B$ and let $H$ be its diagonal.
The two direct factors commute, so their list is nonpersistent.
Each supplements $H$, and their intersection is trivial.
Lemma~\ref{lem:real} gives a core-free action of capacity two,
which can be lowered to one. The affine action of
$\F_2[B]\rtimes B$ on its regular module is faithful with
transitive translation subgroup, hence has infinite capacity.
\end{proof}

For $B=1$ the action is regular. Either some chain centralizer
is proper or they are all the whole group. Both cases occur, for
$S_3$ and $C_2$ respectively, by \eqref{eq:F}.

\subsection{The diagonal image of the stabilizer}
Use $I=I_\U$ and $I<T\le I^{[2]}$ as in Section~\ref{sec:intro}.
In particular $r(T)\ge3$. A \emph{realization} of $(\U,T)$ is a finite group $E$
containing $B$ core-freely with an epimorphism $E\to T$ extending
$\delta_\U$ such that the kernels $W_i=\ker(E\to B/U_i)$ form a
nonpersistent list.
By Lemma~\ref{lem:words} this is precisely the requirement that
$E$ witness passage at some stage $n$.

\begin{proposition}\label{prop:transfer}
The capacities greater than two and finite are exactly the $r(T)$
arising from realizations with $\U\supseteq\Zc(B)$. In particular
they are bounded above by $\chh(B)$.
\end{proposition}
\begin{proof}
Start with a faithful action of capacity $r>2$ finite. List the
distinct members $Z_i$ of $\Zc(G)$ and set $U_i=B\cap Z_i$.
Then $G/Z_i=BZ_i/Z_i\simeq B/U_i$. The joint image $T$ of $G$
in the product contains $I$, and for every set $A$ of indices
\begin{equation}\label{eq:supp}
 \operatorname{pr}_A(T)=\operatorname{pr}_A(I)
      \quad\Longleftrightarrow\quad B\bigcap_{i\in A} Z_i=G.
\end{equation}
In particular the images agree on pairs. If $U_i=U_j$, the
two maps from $G$ agree by pair agreement and hence $Z_i=Z_j$.
Thus $r(T)=r$ for this family of distinct kernels.

The list $(U_i)$ is nonpersistent in $B$. Each missing
$C\in\Zc(B)$ contains some $U_i$. Adjoin $B/C$ using the
composition $G\to B/U_i\to B/C$. Every projection to $a$ new
or old coordinates is determined by at most $a$ old coordinates,
so the first failure is unchanged. All old kernels remain, so
nonpersistence in $G$ is preserved. This gives the required
realization. Conversely, in any realization \eqref{eq:supp} holds
with $G,Z_i$ replaced by $E,W_i$. Lemma~\ref{lem:real} now gives
capacity $r(T)$ with stabilizer $B$. Since
$T\le I^{[r(T)-1]}$ and $T>I$, we have $r(T)\le g(\U)$.
\end{proof}

Two observations will be useful. First, if $g=g(\U)\ge3$ then
$T=I^{[g-1]}$ has $r(T)=g$ because a point outside $I$ must fail some
test of size at most $g$. Second, for any nonpersistent family
$\U$ with $g\ge3$, adjoining the missing members of $\Zc(B)$
cannot decrease $g$. Extend a tuple in $I^{[g-1]}\setminus I$
by the same quotient maps as in the proof. This also shows why
the mandatory family enters an upper bound.

\section{Normal cosets and the Fitting subgroup}\label{sec:helly}

Let $1\ne P\norm B$. Write $h_B(P)$ for the least positive
integer $k$ for which every finite family of cosets in $P$ of
$B$-normal subgroups with empty intersection has a subfamily of
size at most $k$ with empty intersection. Here subgroups may repeat.

\begin{lemma}\label{lem:helly}
One has $h_B(P)=\max\{2,1+\mu_B(P)\}$.
\end{lemma}
\begin{proof}
Two different singletons give the lower bound two. If
$W/K\simeq V^d$ is a section as in the definition, impose the
$d$ coordinate equations $w_i=0$ and the equation
$\sum_i w_i=v$ for $0\ne v\in V$. Their preimages in $W$ are
cosets in $P$ of $B$-normal subgroups. Only the full family is
inconsistent.

Conversely let a minimal inconsistent family have $t\ge3$ members.
Translate on the left so that the first $t-1$ cosets are subgroups
$U_i$ and the last is $aU_t$. Put
\[
 K=\bigcap_{i<t}U_i,\qquad
 Y_i=\bigcap_{\substack{j<t\\j\ne i}}U_j\quad(i<t).
\]
The $Y_i/K$ form an internal direct product in $P/K$ because distinct
factors commute modulo $K$ and the product of the other factors
lies in $U_i/K$. Under $P/K\to P/KU_t$, the intersection $A$
of their images contains the nonidentity element $aKU_t$ by
minimality. It is abelian because it lies in two commuting images.
It is also $B$-invariant. A maximal proper $B$-invariant subgroup
of $A$ gives a simple elementary abelian quotient $V$. Write $A_0$ for the kernel of $A\to V$.
In $Y_i/K$ let $L_i,M_i$ be the preimages of $A,A_0$ under
the map to $P/KU_t$. They are normal under $B$, and
\[
 \left(\prod_{i<t}L_i\right)\bigg/\left(\prod_{i<t}M_i\right)
       \simeq_B \prod_{i<t}(L_i/M_i)\simeq_B V^{t-1}.
\]
Pull the two products back along $P\to P/K$. This proves the
upper bound.
\end{proof}

\begin{proposition}\label{prop:fitting}
If $B\ne1$ then $R(B)\ge1+\mu_F(B)$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:lowering} it suffices to consider a
section $W/K\simeq V^{r-1}$ with $W\le F(B)$ and $r\ge3$.
Set $T=V\rtimes B$. Since $W$ acts trivially on $W/K$, it acts
trivially on $V$, so $U=V\times W$ is nilpotent and normal in $T$.
Use $B$-module coordinates on $U/K$ given by
\[
  (v,w_1,\ldots,w_{r-1})
    \longmapsto (v-\textstyle\sum_j w_j,w_1,\ldots,w_{r-1}).
\]
The image of $B\cap U$ is the zero-sum submodule (the kernel of
addition). Let $Z_i$ be the preimages in $U$ of the $r$ coordinate
kernels. They are normal in $T$ since $U/K$ is abelian and
$T=UB$. Their full intersection is $K\le B$. Every proper
subfamily has intersection containing the preimage of a missing
axis. The sum of the new coordinates is the original $v$.
Hence the preimage of any axis meets every coset of $B$ in $T$
and therefore supplements $B$.

To remove the core, for each prime $q\mid |U|$ let $U_{q'}$ be
the characteristic Hall $q'$-subgroup of $U$. Put
\[
 M=\prod_{q\mid |U|}\F_q[T/U_{q'}],\qquad E=M\rtimes T.
\]
The action of $T$ on $M$ is faithful since $\bigcap_q U_{q'}=1$.
Thus $B$ has trivial core in $E$. For the Sylow subgroups $U_q$ of $U$ and the respective
module factors $M_q$, we have
\[
 M\rtimes U=\prod_{q\mid |U|}(M_q\rtimes U_q).
\]
Each $U_q$ acts trivially on all $M_\ell$ indexed by primes
$\ell\ne q$, so this is
a direct product of groups of prime-power order. Append the preimages of the $Z_i$ to $\Zc(E)$.
Every old entry contains $M\rtimes U$ by \eqref{eq:F}, so an
intersection of fewer than $r$ entries still contains the full
preimage of a missing axis and supplements $B$. The $r$ new
entries fail together since their intersection is $M\rtimes K$.
Apply Lemma~\ref{lem:real}.
\end{proof}

\begin{proof}[Proof of Theorem A]
Proposition~\ref{prop:transfer} gives the upper bound and
$\chh(B)\le h_B(B)$ by restriction of the allowed cosets.
Lemma~\ref{lem:helly} makes the bound finite. Propositions
\ref{prop:lowering} and \ref{prop:fitting} give the remaining
assertions, with the regular case treated separately above.
\end{proof}

\begin{corollary}\label{cor:nil}
For nontrivial nilpotent $B$ with Sylow subgroups $B_p$,
\[
 R(B)=1+\mu(B)=
 1+\max_{p,\,W\norm B_p}\dim_{\F_p} W/[W,B_p]W^p .
\]
For nontrivial abelian $B$ this is one plus the least number of
generators of $B$. In particular $R((C_{p^a})^d)=d+1$ for $a,d\ge1$.
\end{corollary}
\begin{proof}
The bounds coincide since $F(B)=B$ and $\mu(B)\ge1$.
In a $p$-section one may replace the numerator by its Sylow
$p$-subgroup. Other Sylow factors centralize it and the only
simple $\F_pB_p$-module is trivial. The largest trivial elementary
abelian quotient of $W$ is the one displayed. For abelian $B_p$,
$\dim W/W^p=\dim W[p]\le\dim B_p[p]$, with equality for $W=B_p$.
The structure theorem for finite abelian groups finishes the proof.
\end{proof}

\begin{example}[All finite capacities at a single degree]\label{ex:parity}
Let $m\ge2$, $G=S_3^m=P\rtimes H$ with $P=C_3^m$ and
$H=\F_2^m$ acting by independent signs. For $1\le j\le m$ put
\[
 B_j=\{t\in H:t_1+\cdots+t_j=0\}.
\]
All $B_j$ are isomorphic to $C_2^{m-1}$. Each is core-free since
a normal subgroup contained in $H$ centralizes $P$, on which $H$
acts faithfully. The action
on $G/B_j$ has degree $2\cdot3^m$ and capacity $j$. The case
$j=m$ is the parity action of \cite[Theorem 4.1]{Li}.

Indeed the only join-irreducibles in $P$ are the coordinate
lines, since their characters are distinct. Every nontrivial
normal subgroup meets $P$ nontrivially, as $C_G(P)=P$. For
$J\in\J(G)$ with $J\not\le P$ we have $[J,G]\le J\cap P\le J^-$.
Thus each maximal chain contains exactly one coordinate line,
and its centralizer imposes just $t_i=0$ for the corresponding
index $i$. A set of these equations cuts out a subgroup of
$H$ that fails to supplement $B_j$ precisely when all the first
$j$ coordinates have been set to zero. This gives the claim and,
by Corollary~\ref{cor:nil}, exhausts the finite spectrum.
\end{example}

\section{Lifting the diagonal map one prime at a time}\label{sec:lift}

To prove Theorem B it suffices by Proposition~\ref{prop:transfer}
to realize $(\U,I^{[g-1]})$ when $\U$ attains the maximum in
\eqref{eq:g} and $g=\chh(B)\ge3$. Two difficulties are distinct.
The diagonal map may have kernel, and even an injective lift may
have a nontrivial core. We use conjugation to deal with both.
The constructions use standard finite group theory, including
Schur--Zassenhaus and the Frattini properties of finite $p$-groups
\cite{KS}.

\subsection{Enlarging normal subgroups by \texorpdfstring{$p$}{p}-groups}
Recall that for normal subgroups $V,W$ we write $R_W(V)$ for the stable value of repeated commutation with $W$, starting at $V$.
The next lemma allows us to enlarge several normal subgroups
at once. The assumption on their common intersection will be
used to rule out a surviving subgroup of order prime to $p$.

\begin{lemma}\label{lem:liftenlarge}
Let $V_0\le V$ and $W_0\le W$ be normal subgroups of a finite group $E$. If $V/V_0$ has order prime to $p$ and $W/W_0$ is a $p$-group, then
\[
                  R_W(V)/R_{W_0}(V_0)
\]
has order prime to $p$. For the second assertion, suppose $W_i^0\le W_i$ are normal in $E$, with all $W_i/W_i^0$ and $\bigcap_i W_i^0$ $p$-groups. If $(W_i^0)$ is nonpersistent then so is $(W_i)$.
\end{lemma}
\begin{proof}
Pass to the quotient by $R_{W_0}(V_0)$, which lies in both $V_0$ and $W_0$. Use the same letters for images. Put $X=R_W(V)$. By monotonicity the smaller stable output was contained in the larger one before passage to the quotient. Now $X\le W_0$ since commutation with $W$ eventually kills the image of $W$ modulo $W_0$. The subgroup $L=X\cap V_0$ is nilpotent since $L\le W_0$ and sufficiently many commutations of $V_0$ with $W_0$ give $1$. Also $X/L$ has order prime to $p$. Thus the Sylow $p$-subgroup $P$ of $L$ is normal in $E$ and is Sylow in $X$.

The action of $W_0$ on $P$ has $p$-power order. Indeed the
filtration by successive commutation of $P$ with $W_0$ ends in
$1$. It induces a flag in $P/\Phi(P)$ with trivial action on the
successive factors, so the image there is unitriangular. The
kernel of $\Aut(P)\to\Aut(P/\Phi(P))$ acts freely on the ordered
lifts of any fixed basis by the Frattini property. The number of
such lifts is a power of $p$, so this kernel is a $p$-group.
Since $W/W_0$ is a $p$-group, the image $A$ of $W$ in $\Aut(P)$
is also a $p$-group.

By Schur--Zassenhaus the normal Sylow $p$-subgroup $P$ has
a complement $D$ in $X$. The group $D$ centralizes $P$ since
$D$ has order prime to $p$ and $X\le W_0$. Thus $X=P\times D$,
with $D$ characteristic as the unique Hall $p'$-subgroup of $X$.
Projecting $X=[X,W]$ to $P$ now gives $P=[P,W]$. But $P\rtimes A$
is a finite $p$-group, so repeated commutation with $A$ eventually
kills $P$. This forces $P=1$, as required.

For any ordering of the entries, start both iterations at $E$ and compare the successive stable outputs by the first assertion. At the end the smaller output is $1$ by Lemma~\ref{lem:words}. Thus the larger one has order prime to $p$. Each operation $R_{W_i}$ lands inside $W_i^0$ and all further operations only decrease the output. The final subgroup therefore lies in $\bigcap_i W_i^0$, so is trivial. Apply Lemma~\ref{lem:words} again.
\end{proof}

\subsection{Split extensions at one prime}
Fix a prime $p$ and a nonempty nonpersistent list $(U_i)$ of normal subgroups of $B$. We now allow repeated entries. For the induction below we allow any subgroup
\[
             T\le\prod_i B/U_i
\]
containing the diagonal image $\delta(B)$, where $\delta(b)=(bU_i)_i$, such that for each pair $i,j$ its entries agree in
\[
                  (B/U_iU_j)/O_p(B/U_iU_j).
\]
Write $K=\bigcap_i U_i$. Call these data \emph{admissible at $p$}. We seek a finite split extension $E=N\rtimes T$ by a $p$-group $N$, and a homomorphism $\beta:B\to E$ lifting $\delta$, with two properties.
\begin{enumerate}
\item The kernels $W_i=\ker(E\to B/U_i)$ form a nonpersistent list.
\item For every nontrivial normal $p$-subgroup $A$ of $B$ contained in $K$, there are $a\in A$ and $n\in N$ with
\[
                        n\beta(a)n^{-1}\notin\beta(B).
\]
\end{enumerate}
Call this the \emph{lifting property at $p$} when it holds for every such list and target on $B$. The second requirement only needs to be tested on minimal normal subgroups inside the indicated $A$.

\begin{lemma}\label{lem:combine}
If $B\ne1$ has the lifting property at all primes dividing its
order, then $R(B)=\max\{2,\chh(B)\}$.
\end{lemma}
\begin{proof}
Only the case $g=\chh(B)\ge3$ needs proof. Take $\U$ and $T=I^{[g-1]}$
as above. The list $\U$ is nonpersistent. Entries agree exactly in
$B/U_iU_j$ because every pair comes from a single element of $B$.
The data are thus admissible at every prime. Form the fibre product
over $T$ of the split extensions given by the lifting property at
each $p\mid |B|$. Include one more split extension
\[
 \left(\prod_i\F_2[B/U_i]\right)\rtimes T
\]
with the regular action in each coordinate and the zero module
component in the lift of $B$. Its coordinate kernels are
nonpersistent by joint projection onto the individual regular
semidirect products, since in projection $i$ the image of kernel $i$
is abelian. All combined kernels are therefore nonpersistent,
by joint projection to the factors of the fibre product.

Write $\beta$ for the combined lift. The inverse image $D$ in
$B$ of the core of $\beta(B)$ is contained in $K$. Indeed,
conjugation by the last modules must leave the module component
zero for all elements of $\beta(D)$, forcing the action of $D$
on each module to be trivial. Since $\U$ is nonpersistent, so
is the list with every entry replaced by $K$. Hence $K$ is
nilpotent. If $D\ne1$, a nontrivial Sylow subgroup of $D$ is
normal in $B$. The witnessing conjugation at that prime contradicts
membership in the core, since the fibre product projects onto
each factor. Thus $D=1$, which gives both injectivity and
core-freeness. Proposition~\ref{prop:transfer} applies.
\end{proof}

\section{The case of a normal Sylow subgroup}\label{sec:hall}

Suppose $P=O_p(B)$ is Sylow, and write $B=P\rtimes H$.
For admissible data put $C_i=U_i\cap H$ and $Z_i=PU_i=P\rtimes C_i$.
Indeed the image of $U_i$ in $H$ equals $C_i$, since
$PU_i/U_i$ is a $p$-group and $H$ is a $p'$-group. The list
$(Z_i)$ remains nonpersistent because every chain centralizer contains
$P$ by \eqref{eq:F}. Let
\[
 S=\im\left(T\longrightarrow\prod_i H/C_i\right),\qquad
 S_i=\ker(S\to H/C_i).
\]
The pair condition becomes exact in $H/C_iC_j$, a $p'$-group.
Consequently each pair of coordinates of an element of $S$ is
realized by one element of $H$ (two cosets intersect precisely
when their images agree modulo the product of their kernels).
The map $H\to S$ need not be injective.

\subsection{Extending the action through pair projections}
\begin{lemma}\label{lem:hall-local}
There is a unique action of $S$ on $P$ with the following property. For each $i$, its restriction to the fixed subgroup $C_P(C_i)$ agrees with the $H/C_i$ coordinate action. Every $H$-invariant subgroup $U\leq P$ is $S$-invariant. If $L\leq S$ and $D\leq H$ have equal images in each individual $H/C_i$, then
\[
                        [U,L]=[U,D].
\]
Here the brackets denote subgroups of $P$ generated by the respective action differences.
\end{lemma}
\begin{proof}
Call a nonidentity $H$-invariant subgroup $A$ \emph{simple on top} if $A/\Phi(A)$ is a simple $\mathbb F_pH$-module. Every $H$-invariant $p$-subgroup $U$ is generated by such subgroups inside it. In fact decompose $U/\Phi(U)$ into simple summands by coprimality. For each summand take an $H$-invariant subgroup $A$ inside its preimage minimal subject to mapping onto it. The resulting surjection from $A/\Phi(A)$ is an isomorphism, since otherwise an invariant complement to its kernel would lift to a smaller such subgroup. The chosen subgroups generate $U$ by the Frattini property. The same minimal-lift argument applies to any invariant section with simple elementary abelian quotient.

For $A$ simple on top, a normal subgroup $C_i$ either fixes $A$ pointwise or satisfies $[A,C_i]=A$. Indeed its action differences on the top form an $H$-submodule. If they span the top, apply the Frattini property. In the other case the kernel of $\operatorname{Aut}(A)\to\operatorname{Aut}(A/\Phi(A))$ is a $p$-group, so the coprime action is trivial. To see the kernel assertion directly, the kernel acts freely on all ordered lifts of a fixed basis of the top, and their number is a power of $p$.

At least one $C_i$ fixes $A$ pointwise. Otherwise $[A,Z_i]\geq A$ for every $i$, contradicting nonpersistence by taking arbitrarily long repeated commutators. More generally, if $A,A'$ are simple on top and $[A,A']\ne1$, there is an $i$ such that $C_i$ fixes both pointwise. If none exists, assign $Z_i$ to $A$ if $[A,Z_i]\ge A$, and to $A'$ otherwise. Start both sides at $B$ and successively commute with arbitrarily many copies of the entries assigned to that side. The two outputs still contain $A,A'$ respectively. Their mutual commutator is therefore nontrivial, which leads to a contradiction. For normal subgroups the three-subgroup lemma gives
\[
 [X,[Y,Z]]\le [[X,Y],Z]\,[[X,Z],Y].
\]
Induction on the length of the right bracket puts the commutator
of the two outputs in the product of left-normed brackets on the
same entries in various orders. We may delete the initial copies
of $B$ by monotonicity. For an empty side the output is $B$ and the same inclusion follows from normality. This contradicts nonpersistence.

\emph{A presentation of $P$.}
Refine the lower exponent-$p$ central series of $P$ to a central
series with simple elementary abelian $H$-sections. In each layer
take a subgroup $A$ as above mapping onto the layer with kernel
$\Phi(A)$, and lift a basis through $A$. Order the resulting
generators $x_1,\ldots,x_e$ from the top layer downwards. Every
element has a unique ordered word with exponents from $0$ to $p-1$.
Use the power and commutator relations
\[
 x_j^p=u_j,\qquad [x_j,x_i]=u_{ji}\quad(i<j),
\]
where the right sides are ordered words on $x_{j+1},\ldots,x_e$.
Such words exist by centrality and the exponent of the layers.
These relations present $P$. In the abstract group defined by
them, suppose the subgroup of generators after $x_i$ is finite.
Conjugation by $x_i$ sends this subgroup into itself, hence onto
itself. Adjoining $x_i$ increases its order by at most $p$.
Induction from the last generator gives the bound $p^e=|P|$, and
the presentation already maps onto $P$.

\emph{The substitution on ordered words.} For $t\in S$ choose representatives $h_i\in H$ of its coordinates. Send each chosen generator in a lift $A$ to its image under $h_i$ for any $i$ such that $C_i$ fixes $A$ pointwise. Pairwise agreement makes this independent of $i$, because one element of $H$ realizes any prescribed pair of coordinates. Before asserting that this gives a homomorphism, we check that
on the ordered word of any $x\in C_P(C_i)$ the substitution gives
the image of $x$ under $h_i$. To see this, the leading component of a fixed element is fixed by $C_i$, and the fixed space in its simple layer is either zero or the whole layer by normality. In the latter case $C_i$ fixes its chosen lift pointwise. Remove this component and continue down the series.

A power relation is respected by applying a representative for its generator. A commutator relation with a nontrivial left side is respected using a single representative of a coordinate whose kernel fixes both lifts. Its right side is fixed by that kernel as well. For a commuting pair of generators the same proof works if the two chosen subgroups do not commute. If the lifts commute, the images still lie in those same commuting subgroups. Hence the substitution is an endomorphism. On each $C_P(C_i)$ the substitutions compose according to the coordinate action, and those subgroups generate $P$. This proves the action law, invertibility and uniqueness.

Finally each invariant $U$ is generated by subgroups simple on top, each contained in some $C_P(C_i)$. On each of these subgroups every element of $L$ acts as some element of $D$, and conversely. Both preserve $U$. The action-difference subgroup $[U,D]$ is normal in $U$ by the commutator product identity, and likewise for $L$. Checking the generators therefore proves equality.
\end{proof}

\subsection{A lift with a conjugation witness}
\begin{proposition}\label{prop:hall}
If $O_p(B)$ is Sylow, then $B$ has the lifting property at $p$.
\end{proposition}
\begin{proof}
We first show that $(P\rtimes S_i)_i$ is nonpersistent in
$P\rtimes S$ for the action just constructed. For a string $w$
of indices let $B(w)$ be the bracket starting at $B$ and continuing
with the corresponding $Z_i$ in order. Define $H(w),S(w)$ in the
same way starting at $H,S$ with $C_i,S_i$ respectively. For example, $S((i))=[S,S_i]$ for the one-letter string $(i)$. Write
$D(w)=B(w)\cap P$. Then $H(w)\le B(w)$, and $H(w),S(w)$ have identical
individual coordinate images. Indeed the image of $S_i$ in
$H/C_j$ is $C_iC_j/C_j$ by pair agreement and the presence of
the diagonal. The assertion follows by taking brackets in each
coordinate.

By Lemma~\ref{lem:hall-local}, $D(w)$ is $S$-invariant and
$[P,S(w)]=[P,H(w)]\le D(w)$. Thus $D(w)\rtimes S(w)$ is normal
in $P\rtimes S$. The bracket starting at $P\rtimes S$ for $w$
lies in this subgroup by induction. In passing from $w$ to $wi$
the terms in $P$ are controlled by
\[
 [D(w),P],\qquad [D(w),S_i]=[D(w),C_i],\qquad
 [P,S(w)]=[P,H(w)],
\]
all contained in $D(wi)$, while $[S(w),S_i]=S(wi)$.
These inclusions suffice since $D(wi)\rtimes S(wi)$ is normal.
Once every index occurs, $S(w)\le\bigcap_i S_i=1$. With sufficiently
many occurrences $B(w)=1$ as well. The same vanishing holds for
brackets without the initial ambient group by deleting the first
index of the string and starting instead with the ambient group
as an upper bound. This proves the assertion.

Let $\tau$ generate a cyclic group of order $p$ shifting $p$ copies of $P$, and let $S$ act
diagonally. Put
\[
 N=P^p\rtimes \langle\tau\rangle,\qquad E_*=N\rtimes S,
\]
where $S$ acts trivially on the shifting group. The coordinate
kernels $N\rtimes S_i$ have normal subgroups $P^p\rtimes S_i$ of
index $p$. Indeed $P^p\rtimes S_i$ is the kernel of the natural
map $E_*\to \langle\tau\rangle\times (S/S_i)$. The latter list is nonpersistent by projection of
$P^p\rtimes S$ to each $P\rtimes S$, and has common intersection
$P^p$. Lemma~\ref{lem:liftenlarge} gives nonpersistence in $E_*$
for the full kernels.

The map $B\to E_*$ using the first copy of $P$ and the diagonal
image of $H$ is a homomorphism because the action on that image agrees
with the original one by Lemma~\ref{lem:hall-local}. Pull $E_*$
back along $T\to S$, using $\delta_{\U}$ as the second component
of the lift. The resulting extension of $T$ is split with kernel
$N$. Its coordinate kernels are nonpersistent by joint projection
to $E_*$ and $T$ (in $T$ the $i$th kernel vanishes on coordinate
$i$). Every normal $p$-subgroup of $B$ lies in $P$. A cyclic
shift moves any nonidentity element of its first copy outside the
lifted image. This gives the witness.
\end{proof}

\section{Descent to a section}\label{sec:descent}

We now show that every failure of the lifting property gives
a section of the type excluded in Theorem B. Fix $p$.
If the lifting property fails, choose a section of $B$ of
least order where it fails at this prime. Until the end of the
reduction denote that section by $B$ and fix failing data.
There is a minimal normal subgroup $A$ of $B$ which is a
$p$-group contained in $K$. Otherwise $E=T$ and $\beta=\delta$
would suffice. Indeed, every nontrivial normal $p$-subgroup inside
$K$ would contain such a minimal normal subgroup, and the coordinate
kernels in $T$ are nonpersistent by projection to each coordinate.

If $B$ has nontrivial normal subgroups $D_1,D_2$ with $D_1\cap D_2=1$, project the data to $B/D_j$, using the images of all $U_i$ and the image $T_j$ of $T$ in the corresponding product. The pair condition descends since images of normal $p$-subgroups under epimorphisms are normal $p$-subgroups. Pull the two split extensions back to $T$ and take their product over $T$. This gives a split extension by the product of their kernels. Its projections to the two extensions and to $T$ are jointly injective, proving nonpersistence. Each nontrivial normal $p$-subgroup in $K$ survives in one quotient, where the witness lifts using the corresponding kernel factor. This contradicts failure. Distinct minimal normal subgroups have
trivial intersection, so $A$ is the unique minimal normal subgroup
of $B$. In particular every nontrivial normal subgroup contains $A$.

One may work with any nonempty nonpersistent sublist $J$ instead of the full list, replacing $T$ by its projection $T_J$. Indeed $A$ remains in the common kernel. Pull the extension back to $T$ and project jointly to the smaller extension and to $T$. The selected entries suffice in the first projection and all the entries suffice in the second. A witness from the smaller extension is unchanged in that projection.

\begin{lemma}[Passage to a normal subgroup]\label{lem:liftwreath}
For the minimal failure above there cannot exist a nonempty nonpersistent sublist $J$ and a proper normal subgroup $D$ containing $A$ such that all $DU_i/D$ for $i\in J$ are $p$-groups.
\end{lemma}
\begin{proof}
Use the sublist alone and write $T$ for its projected target. Put
\[
 H=B/D,\quad P_i=DU_i/D,\quad V_i=U_i\cap D,\quad
 Q=\operatorname{im}\left(T\longrightarrow\prod_i H/P_i\right),
 \qquad L=\ker(T\to Q).
\]
View $L$ as a subgroup of $\prod_i D/V_i$ containing the diagonal image of $D$. The $V_i$ form a nonpersistent list in $D$ by inclusion. The natural map $D/(V_iV_j)\to B/(U_iU_j)$ need not be onto.
Its kernel is $(D\cap U_iU_j)/(V_iV_j)$, a subgroup of a $p$-group.
Indeed the quotient $U_iU_j/(V_iV_j)$ is generated by the two normal $p$-subgroups given by the images of $U_i,U_j$, so this entire quotient is a $p$-group. Consequently the preimage in $D/V_iV_j$ of $O_p(B/U_iU_j)$ is a normal $p$-subgroup. Thus $L$ satisfies the required pair condition for $D$. By minimality there is a split extension
\[
                       E_D=N_D\rtimes L
\]
and a lift $\beta_D:D\to E_D$ as above. Write $\lambda:E_D\to L$ for its projection and $\sigma:L\to E_D$ for a splitting.

Each $\ker(Q\to H/P_i)$ is a $p$-group. In fact in coordinate $j$ its elements map into $O_p(H/P_iP_j)$ by pair agreement. The preimage in $H/P_j$ is a $p$-group because $P_iP_j/P_j$ is one. The coordinates together separate elements of $Q$.

\emph{Embedding the quotient.} We use the regular wreath construction (compare \cite{Wreath}). First arrange that $H$ acts freely by right translation on the indexing set of the wreath product. There is a finite split extension $\widehat Q\to Q$ by a $p$-group containing a copy of $H$ over its diagonal map $\theta:H\to Q$. Explicitly put $M=\ker\theta=\bigcap_iP_i$ and take $\widehat Q=M^Q\rtimes Q$ with the regular permutation action. On each right $\theta(H)$-orbit choose a representative $q_0$, and for $q=q_0\theta(h)$ choose $r(q)\in H$ with $\theta(r(q))=q_0^{-1}q$. The map
\[
 h\longmapsto\left((r(q)h r(q\theta(h))^{-1})_{q\in Q},\theta(h)\right)
\]
is an embedding by cancellation. We use the wreath product convention $(f,x)(g,y)=((f(q)g(qx))_q,xy)$. Identify $H$ with this embedded subgroup.

Put $\widehat T=T\times_Q\widehat Q$. The map $\widehat T\to T$ splits with $p$-group kernel, and $B$ maps to $\widehat T$ by $b\mapsto\widehat\delta(b)=(\delta(b),bD)$. The kernel of $\widehat T\to\widehat Q$ is $L$. Choose a section $s:\widehat Q\to\widehat T$ of sets, with $s(1)=1$, such that $s(h)=\widehat\delta(b_h)$ for $h\in H$, where $b_h$ represents $h$ in $B$ and $b_1=1$. For $t\in\widehat T$ write $\bar t$ for its image in $\widehat Q$. The homomorphism
\[
 \iota:\widehat T\longrightarrow L^{\widehat Q}\rtimes\widehat Q,\qquad
 t\longmapsto\left((s(q)t s(q\bar t)^{-1})_{q\in\widehat Q},\bar t\right)
\]
is injective. Pull back $E_D^{\widehat Q}\rtimes\widehat Q$ along $\iota$ using $\lambda$ in each slot. The resulting group $E$ maps to $\widehat T$ with kernel $N_D^{\widehat Q}$ and this map splits by $\sigma$ in each slot. Thus $E\to T$ is split with $p$-group kernel $N$.

\emph{Lifting the stabilizer.} Lift $\widehat\delta(b)$ to $E$ as follows. In slot $q\in H$ put
\[
                       \beta_D(b_q b b_{q(bD)}^{-1}).
\]
This lies over the prescribed slot in $L$. In all slots $q\notin H$ use $\sigma$ applied to the prescribed slot. Right multiplication by $bD$ preserves the two sets of slots. Cancellation on the first set and the homomorphism property of $\sigma$ on the second prove the lift $\beta$ is a homomorphism. Choose $a\in A$ and $n_D\in N_D$ witnessing the second property in $D$, which is possible since $A$ is a nontrivial normal $p$-subgroup of $D$ inside every $V_i$. Use $n_D$ in the identity slot and $1$ elsewhere. If the resulting conjugate of $\beta(a)$ were $\beta(b)$, projection to $\widehat Q$ would imply $b\in D$. The identity slot would then give the excluded membership in $\beta_D(D)$.

\emph{Checking the kernels.} Put $W_i^0=W_i\cap\ker(E\to\widehat Q)$. Each $W_i/W_i^0$ is a $p$-group by the property of $Q$ proved above and the $p$-group kernel of $\widehat Q\to Q$. Their smaller common intersection $\bigcap_i W_i^0$ lies in $N$. In every slot the image of $W_i^0$ lies in $\ker(E_D\to D/V_i)$, since for $\bar t=1$ the slot is over $s(q)t s(q)^{-1}$, whose $i$th coordinate is trivial when that of $t$ is trivial. Here $t\in\widehat T$ has trivial image in $\widehat Q$,
so its first component lies in $L$, and conjugation in $T$
preserves its trivial $i$th coordinate. The projection of the pullback $E$ to
$E_D^{\widehat Q}\rtimes\widehat Q$ is injective since $\iota$ is.
The smaller kernels lie in the base group, where the slot
projections are jointly injective homomorphisms. A bracket
with sufficiently many copies of every $W_i^0$ therefore vanishes
in each slot, by the kernel condition on $E_D$, and hence in $E$.
This proves nonpersistence without any normality assumption on the
slot images in $E_D$. Lemma~\ref{lem:liftenlarge} gives nonpersistence of the original kernels. This contradicts failure.
\end{proof}

\subsection{The structure of a minimal failure}
\begin{proof}[Proof of Theorem B]
Continue with a minimal failure at $p$. If $A$ is noncentral, let $J$ consist of the indices with $[A,U_i]=1$. Every other entry satisfies $[A,U_i]=A$ by minimal normality. Thus $J$ is nonempty and nonpersistent. Indeed any nontrivial stable output on $J$ is normal in $B$ and contains $A$, so the other stable operators preserve a subgroup containing $A$, contrary to Lemma~\ref{lem:words}. For the empty list use $B$ as starting output. Being a minimal normal $p$-subgroup, $A$ is elementary abelian. Hence $D=C_B(A)$ is a proper normal subgroup containing $A$ and all the selected entries, contrary to Lemma~\ref{lem:liftwreath}. Hence $A$ is central of order $p$.

If $O_p(B)$ is Sylow, Proposition~\ref{prop:hall} rules out failure.

If $B$ has a nontrivial $p$-group quotient, then its kernel can be chosen proper and nontrivial since $B$ is not a $p$-group. This kernel contains $A$, and Lemma~\ref{lem:liftwreath} applies to the entire list. Thus a minimal failure has all three stated properties.

Consequently under the hypotheses of Theorem B the original
group has the lifting property at every prime. The endpoint
formula follows from Lemma~\ref{lem:combine}.

The Fitting height of a solvable group is the minimum length of a normal series with nilpotent factors. A section $C$ of a solvable group of Fitting height at most three again has height at most three, by restricting and projecting a normal series with nilpotent factors. Writing $A$ for the unique minimal normal subgroup in condition (i), we have $F(C)=O_p(C)$ since any nontrivial normal subgroup contains $A$. Write $H=C/F(C)$. Then $O_p(H)=1$ and $F(H)$ is a $p'$-group. The first term above $1$ of a series of length at most three with
nilpotent factors lies in $F(C)$. Thus $H$ has height at most two
and $H/F(H)$ is nilpotent. Any nontrivial Sylow $p$-subgroup of
the latter would give a nontrivial $p$-group quotient of $C$,
contrary to (ii). Both $F(H)$ and $H/F(H)$ thus have order
prime to $p$. This contradicts (iii).
\end{proof}

\section{A test in a fixed free product}\label{sec:universal-marked}

Fix $B\ne1$, $\U=(U_i)_{i=1}^s\supseteq\Zc(B)$ and
$I_\U<T\le I_\U^{[2]}$. We now allow infinite groups in the
construction of the test. Use one free generator for each $t\in T$,
including $x_1$ for the identity. Form
\[
 \Gamma=B*F(x_t:t\in T),\qquad
 \pi:\Gamma\twoheadrightarrow T,\qquad
 \pi|_B=\delta_\U,\quad \pi(x_t)=t.
\]
Let $W_i=\ker(\Gamma\to T\to B/U_i)$. For $n\ge1$ define
\[
 D_n=\prod_{(i_1,\ldots,i_{sn})}
               [W_{i_1},\ldots,W_{i_{sn}}],\qquad
 D_\infty=\bigcap_{n\ge1}D_n,
\]
where the product runs over all strings in which each index occurs
exactly $n$ times. These are normal subgroups. With $\gamma_j$
denoting the lower central series, starting at $\gamma_1(X)=X$,
normality and deletion give
\[
 \gamma_{sn}(\ker\pi)\le D_n\le\bigcap_i W_i=\ker\pi,\qquad
 D_{n+1}\le D_n.
\]
For $\nu=n$ or $\infty$ consider the condition
\begin{equation}\label{eq:mark}
 \forall b\in B\setminus\{1\}\quad \exists t\in T\quad
       \forall c\in B,\qquad c^{-1}x_t b x_t^{-1}\notin D_\nu .
\end{equation}
This condition implies $B\cap D_\nu=1$ by normality, taking $c=1$.
It then says that every nonidentity element of $B$ has a conjugate
outside the image of $B$ in $\Gamma/D_\nu$.

It suffices here to use just the marked conjugators $x_t$. Indeed,
for any $w\in\Gamma$ with $\pi(w)=t$, the endomorphism fixing
$B$ and all other generators and sending $x_t$ to $w$ takes
each $W_i$, and hence $D_\nu$, into itself. If $x_t b x_t^{-1}$
lies in $BD_\nu$, so does $wbw^{-1}$. This proves the equivalence
between \eqref{eq:mark} and the natural map $B\to\Gamma/D_\nu$
being injective with core-free image.

\begin{theorem}[The marked test]\label{thm:universal-marked}
For each $n\ge1$, the pair $(\U,T)$ passes stage $n$ if and only
if \eqref{eq:mark} holds for $\nu=n$. This condition is decidable.
The pair admits a finite realization if and only if
\eqref{eq:mark} holds for $\nu=\infty$.
\end{theorem}

\begin{proof}
\emph{Necessity at the specified stage.}
Let $E$ witness passage at stage $n$. Any assignment of lifts
in $E$ of the elements $t$ to the $x_t$ defines a map
$\Gamma\to E$ acting identically on $B$. It sends each $W_i$
into the corresponding kernel in $E$ and kills $D_n$.
For $1\ne b\in B$ choose a conjugator moving $b$ out of $B$ in
$E$. Assign that conjugator to the generator $x_t$ indexed by its
image in $T$. All the words in \eqref{eq:mark} for this $b,t$
then have nonidentity image. The assignment may depend on $b$.

\emph{Residual finiteness at the same stage.}
The group $\Gamma/D_n$ is finitely generated. Its kernel over $T$
has finite index and is finitely generated by Schreier's lemma.
It is nilpotent of class less than $sn$ by the displayed inclusion
above. We recall why this makes $\Gamma/D_n$ residually finite.

For a finitely generated nilpotent group, the lower central
quotients are finitely generated abelian, being generated by
commutators in a finite generating set. Induct on the sum of their
free ranks. Rank sum zero gives a finite group. Otherwise, in
the last infinite lower central term choose an element of infinite
order modulo the next, finite term $L$. A positive power $x$
centralizes $L$. For every $g$ we have $[x,g]\in L$, so
$[x^m,g]=[x,g]^m=1$ for $m=|L|$. This gives a central element
$z=x^m$ of infinite order. Given any nonidentity element $u$,
choose $k$ large enough that $u\notin\langle z^k\rangle$.
Quotienting by $\langle z^k\rangle$ lowers the rank in the chosen
layer and increases none of the other ranks. Induction separates
$u$ in a finite quotient. For a finite extension of this nilpotent
group, separate elements outside it by the finite quotient.
For an element inside, take the core in the extension of a
separating finite-index subgroup of the nilpotent group.

\emph{Sufficiency at the specified stage.}
Assume \eqref{eq:mark} for $\nu=n$. Fix one witness $t_b$ for
each $b\ne1$. Residual finiteness gives a single finite quotient
of $\Gamma/D_n$ preserving the nonidentity of every
$c^{-1}x_{t_b}b x_{t_b}^{-1}$ for $c\in B$. Include the map to
$T$ as a factor of the quotient map and take the joint image $E$.
The witnesses ensure injectivity on $B$ and triviality of its core.
Since $\Gamma\to E$ is onto and the map to $T$ is retained, the
coordinate kernels of $E$ are exactly the images of the $W_i$.
Thus all the required brackets vanish at the original $n$.

\emph{Deciding the test.}
For membership of a word in $D_n$, enumerate the products of
the defining commutators and their inverses, using normal forms
in the free product. Membership in $W_i$ is computable through
the finite coordinate group. For nonmembership, enumerate finite
groups and surjections from $\Gamma$ retaining $\pi$ whose
coordinate kernels satisfy the stage-$n$ identities. Test whether
the word survives in any such image. Every such map kills $D_n$,
and residual finiteness provides a separating image for every word
outside $D_n$. Interleaving the two searches decides membership.
Only finitely many words occur in \eqref{eq:mark}.

\emph{Passage to the intersection.}
Success at stage $n$ implies \eqref{eq:mark} for $\nu=\infty$.
Conversely, fix witnesses at infinity. Each of the finitely many
resulting words is excluded from some $D_n$, and the $D_n$ descend.
One common $n$ thus suffices. Lemma~\ref{lem:words} identifies
success at some stage with finite realization.
\end{proof}

\begin{proof}[Proof of Theorem C]
Apply Theorem~\ref{thm:universal-marked} to the finitely many
families and targets, all enumerable from the multiplication table
of $B$. The sequence $R_n(B)$ is computable and nondecreasing.
By Proposition~\ref{prop:transfer} its eventual value is
\[
 R(B)=\max\bigl(\{2\}\cup
   \{r(T):(\U,T)\text{ satisfies \eqref{eq:mark} at }\nu=\infty\}\bigr).
\]
This argument supplies no stopping rule for a target that fails at
every finite stage.
\end{proof}

\begin{corollary}\label{cor:stage2}
If $\bigcap_i U_i=1$, every target $I_\U<T\le I_\U^{[2]}$ passes
stage two. In particular, if $B\ne1$ and $F(B)=1$, then
$R_2(B)=R(B)=\max\{2,\chh(B)\}$.
\end{corollary}
\begin{proof}
Use $E=(\prod_i\F_2[B/U_i])\rtimes T$ as in
Lemma~\ref{lem:combine}. The diagonal embeds $B$ in the complement,
and the action of $T$ on the module product is faithful, so this
copy of $B$ is core-free. Project onto the $i$th regular
semidirect product. The $i$th kernel maps to an abelian normal
subgroup. After its first occurrence a bracket is inside that
subgroup, and its second occurrence kills the bracket. The projections
are jointly injective. When $F(B)=1$, every mandatory family has
trivial intersection by \eqref{eq:F}. If $g=\chh(B)\ge3$, use a
maximizing family and $T=I_\U^{[g-1]}$. Otherwise Theorem A suffices.
\end{proof}

\Needspace{15\baselineskip}
\begin{example}[An explicit first-stage witness]\label{ex:marked}
Take $B=\F_2^2$ and the three kernels of the linear forms
$a,b,a+b$, together with the mandatory subgroup $B$. Suppressing
the trivial last coordinate, $I=\{(a,b,a+b)\}$ has all two-coordinate
projections full in $T=\F_2^3$, so $r(T)=3$. The regular construction
in Corollary~\ref{cor:stage2} is now $E\simeq D_8^3$, where $D_8$
is dihedral of order eight. Its class is two, so already the
brackets at stage one, of length four, vanish. For a concrete
choice of marked conjugator, let $x_1$ map to the module element
with a basis vector at the identity in each of the three regular
modules. Every nonzero element of $I$ moves this vector. Hence
conjugation by this one lift of the identity moves all three
nonidentity elements out of $B$. This gives $R_1(B)=3$ by
Corollary~\ref{cor:nil}.
\end{example}

\Needspace{18\baselineskip}
\section{Examples and sharp distinctions}\label{sec:examples}

\subsection{An endpoint detected above the Fitting subgroup}
Let $B=S_4^d$ with $d\ge2$. Then
\[
 \mu_F(B)=1,\qquad \mu(B)=d,\qquad R(B)=d+1.
\]
Indeed $F(B)=V_4^d$ for the normal Klein four subgroup $V_4$ in
each factor, and the series through $V_4^d$ and $A_4^d$ has
nilpotent factors. The individual $V_4$ modules are simple and
pairwise nonisomorphic as $B$-modules, since different factors
act nontrivially. The same holds for the $C_3$ factors of the next
layer, with their respective sign actions. The top consists of
$d$ trivial $C_2$ factors. Refining to a chief series gives the
asserted upper bounds by Jordan--H\"older, since a section $V^e$
can be inserted into a chief series with $e$ copies of $V$.
A single $V_4$ factor and the whole top quotient realize the
respective bounds.

Take the $d$ quotient maps to $S_4/V_4$ on individual factors,
and the single map to $C_2$ adding all signs. The list of kernels
is nonpersistent by projection to each $S_4$, since the corresponding
kernel has nilpotent image $V_4$. Prescribe the identity in every
individual quotient and odd total sign. The full tuple is
inconsistent, whereas omission of a single individual quotient
permits an odd permutation in that factor. Omitting the sign
condition also restores consistency. By the observation after
Proposition~\ref{prop:transfer}, $\chh(B)\ge d+1$. The height
bound in Theorem B and the upper bound in Theorem A give equality.

\subsection{Why individual chief factors do not suffice}
Independent signs on a unitriangular group also occur in the
comparison of individual actions in \cite[Section 5]{Li}. Here
the semidirect product itself serves as the prescribed stabilizer.

Let $P$ be the group of upper unitriangular $3$ by $3$ matrices
over $\F_3$, with entries $x,y,z$ in positions $(1,2),(2,3),(1,3)$.
Let $H=C_2^2$ act by
\[
 (\epsilon,\eta):(x,y,z)\longmapsto
              (\epsilon x,\eta y,\epsilon\eta z),
       \qquad \epsilon,\eta\in\{1,-1\},
\]
and put $B=P\rtimes H$. This group of order $108$ has $R(B)=2$.
Using separate chief-factor centralizers as mandatory coordinates
in \eqref{eq:g} would give three.

To see this, let $Z=Z(P)$ and $X=\{y=0\}$. Every nontrivial
normal subgroup of $B$ contains $Z$. Indeed, if it meets $P$ trivially
it centralizes $P$, and $C_B(P)=Z$ by the faithful action of $H$
on $P/Z$. Otherwise its intersection with $P$ meets $Z$
nontrivially. Hence $Z<X$ are join-irreducibles with predecessors
$1,Z$. The characters on their sections are $\epsilon\eta$ and
$\epsilon$. Their common centralizer is $P$, which remains the
centralizer on extending to a maximal chain, since $P\le F(B)$.
Thus $P$ is mandatory.

Consider pairwise consistent cosets for a family containing $P$.
A coordinate with kernel $1$ resolves the whole system, so assume
there is none. Translate so the coset for $P$ is $P$. Every other
coset has a representative in $P$. For $U,V\norm B$ one has
\[
 (UV)\cap P=(U\cap P)(V\cap P)
\]
because the quotient of $UV$ by the right side is a product of
two normal $2$-groups. Pairwise consistency therefore persists
on restriction to $P$. Modulo $Z$, all the subgroups so obtained
are coordinate subspaces of $P/Z$ since the two characters are
distinct. Pairwise consistency fixes each prescribed entry
consistently, giving a common point. Hence $\chh(B)\le2$.

On the other hand the individual chief centralizers are $B$ and
the preimages of the three lines of $H$, as seen by refining
$1<Z<P<B$ and using Jordan--H\"older with operators. In $H$ the
conditions that both entries be zero and that their sum be one
are pairwise consistent. This gives order at least three for that
mandatory family, and the reverse bound follows from
Lemma~\ref{lem:helly}. Indeed, the three order-three factors
have distinct characters and $H$ supplies two trivial order-two
factors, so $\mu(B)=2$.

\subsection{An arbitrarily large loss in the normal-coset bound}
For $a\ge1$ take $V$ over $\F_3$ with basis $(e_u)_{u\in\F_2^a}$.
Let $H$ be generated by translations $e_u\mapsto e_{u+w}$ and
signs $e_u\mapsto(-1)^{v\cdot u}e_u$, with $v,w\in\F_2^a$.
A sign and a translation commute up to the scalar $(-1)^{v\cdot w}$.
Every element is uniquely a sign times a translation times a
scalar $\pm1$ (inspect the basis images). Thus $H$ is a $2$-group
and $H/\{\pm1\}\simeq C_2^{2a}$. The sign characters on the
basis lines are distinct and translations are transitive on those
lines, so $V$ is irreducible.

For $B=V\rtimes H$ every nontrivial normal subgroup contains $V$,
since one meeting $V$ trivially centralizes it and $C_B(V)=V$.
Every maximal chain thus contains $V$ and has centralizer $V$.
A mandatory $V$ coordinate determines all others except a possible
coordinate with kernel $1$, which itself determines everything.
Thus $R(B)=2$ by Theorem A, whereas $\mu(B)=2a$.
Indeed $H/\{\pm1\}$ gives the lower bound. Every elementary
abelian $2$-section is a section of $H$ up to isomorphism, by
taking a Sylow $2$-subgroup of its numerator. A rank of $2a+1$
would force the whole nonabelian group $H$ to be elementary
abelian. A chief series through $V$ has only one factor of
$3$-power order, so an elementary abelian $3$-section contributes
at most one copy of a simple module.

\subsection{Two generators and unbounded endpoints}
Fix a prime $p$ and $c\ge2$. Let $J$ be the nonunital free
associative algebra on $x,y$ over $\F_p$ truncated by killing all
words of length greater than $c$. In the finite $p$-group $1+J$
take $B=\langle 1+x,1+y\rangle$. Then $R(B)\ge c$.
Indeed $1+J^c$ is central elementary abelian. For $1\le i<c$
form the left-normed group commutator starting with $1+x,1+y$,
then taking $i-1$ further copies of $1+x$ and $c-i-1$ copies
of $1+y$. Its degree-$c$ term is the corresponding associative
algebra bracket with $[u,v]=uv-vu$. This follows by expanding
$[1+u,1+v]$ modulo $1+J^{m+n+1}$ for $u\in J^m,v\in J^n$.
The coefficient of $x^iy^{c-i}$ is $(-1)^{i-1}$ because after the
initial $xy$ one must prepend each further $x$ and append each
further $y$. All terms have the same multidegree $(i,c-i)$.
Distinct $i$ therefore give $c-1$ independent central elements.
Corollary~\ref{cor:nil} gives the claim.

\Needspace{29\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.

\end{document}